\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\soft}{\widetilde O}

\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ep}[1]{\href{https://eprint.iacr.org/#1}{Cryptology ePrint Archive, #1}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\numberwithin{equation}{section}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}

\hypersetup{pdftitle={Simultaneous Chosen-Input VOLE and Outer Products from Ring-LWE},pdfauthor={Guy Zyskind}}
\title{\bfseries\fontsize{17}{20}\selectfont Simultaneous Chosen-Input VOLE\\[2pt]and Outer Products from Ring-LWE}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Two parties choose a length-$n$ vector and a scalar after a public
setup. Can they share the product in a single simultaneous exchange
with short messages in both directions? We give a protocol over
$\mathbb Z_M$ under decisional Ring-LWE at an explicit growing modulus.
For polynomially bounded $n,M$ and security parameter $\lambda$, the
uniform reference string and both messages each have
$\widetilde O(\lambda)$ bits. Each party uses
$\widetilde O(n+\lambda)$ bit operations. The vector holder sends
one ring element. Vector message privacy is statistical even given
the setup coins. Scalar message privacy is computational. The same
setup supports polynomially many adaptively chosen pairs, with
fresh coins and negligible total error.

A randomized projection hides the root of a tree. The parties
recover shares of its leaves with one table per depth and round
only once. Packing a second vector of length $d$ into the final
targets gives shares of all $nd$ pairwise products with the same
first message length, $\widetilde O(\lambda+d)$ bits in the other
direction and $\widetilde O(nd+\lambda)$ work. Under additional
obfuscation and pseudorandomness assumptions, the scalar message
can instead be shortened to $\lambda+O(\log^3\lambda)$ bits.
\end{abstract}
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author asked OpenAI's Codex to identify open problems in secure
computation and selected the question of non-interactive vector
oblivious linear evaluation for further work. He directed the search
for a construction and asked to carry the results through review
and publication.

Codex proposed applying a digit-based coordinate reader to a private
tree root and developed the Ring-LWE protocol, its security arguments
and the extension to outer products. It wrote the manuscript and the
Lean and Python checks. A separate Codex agent reviewed the proofs,
checked the costs against prior work and refined the packing and
obfuscation arguments. The appendix specifies the formal coverage.
\clearpage
\pagenumbering{arabic}

\section{Introduction}

Two parties hold $x\in\mathbb Z_M^n$ and $y\in\mathbb Z_M$. They
want outputs $S,R$ with $S-R=xy$. In chosen-input vector oblivious
linear evaluation (VOLE), both parties get to choose their values.
We ask how short their messages can be when each must send before
receiving, the same public setup must work with many different
values of both inputs, and the probability of even one wrong
coordinate must be negligible.

Liu and Liu~\cite{LL} study this simultaneous exchange with separate
privacy games for the two messages. Their pairing protocols send one
group element for the vector and two or three for the scalar, with
a reference string linear or quadratic in the vector length. These
bounds raise the question of reducing the setup cost under SXDH.
We study the tradeoff when one can change the assumption and pay
polylogarithmic factors in the messages. We leave the SXDH question
with constant group-element counts open.

\para{Results}
Take polynomially bounded dimensions and plaintext modulus $M$, and
let $u=\ceil{\log_2(\lambda+2)}$ and $N$ be the least power of two at
least $\lambda$. Under a direct small-secret Ring-LWE assumption in
degree $N$ at modulus $2^{u^3}$, our uniform setup takes $O(Nu^6)$ bits.
Theorem~\ref{thm:ring-vole} gives messages of exactly $Nu^3$ bits from the
vector holder and $O(Nu^{10})$ bits from the scalar holder, with
$\soft(n+\lambda)$ bit operations on each side. The total error is
at most $2^{-u^3+O(u^2)}$. This holds also for odd and composite $M$.
The vector message hides its input statistically even given the setup
coins. The other message hides the scalar computationally. Both claims
allow polynomially many adaptive invocations. They concern the message
games of~\cite{LL}. Applications requiring uniform share distributions
or security against malicious behavior need additional arguments.

Theorem~\ref{thm:ring-outer} extends the protocol to a second input
of length $d$. The parties share the full $n$-by-$d$ outer product
with the same setup and first message length. The second message
takes $\soft(\lambda+d)$ bits. Both parties use $\soft(nd+\lambda)$
bit operations. For scalar inputs, Theorem~\ref{thm:ring-short}
gives another option. Indistinguishability obfuscation and additional
pseudorandomness assumptions allow a $\lambda+u^2+2u^3$ bit scalar
message at the expense of a larger public setup.

\para{How the construction works}
A direct protocol can send a randomized digest for every $N$ input
coordinates. We send one digest for the entire vector. The vector
holder compresses pairs of blocks up a tree using a public linear
function with small coefficients. It then hides the root with a
random binary pad. The scalar holder sends one table to create
shares at the root and one table per depth to read the children
of every node at that depth. A digit decomposition ensures that
each step multiplies earlier errors by small quantities, even when
a table contains large ring elements. This permits a single conversion
at the leaves. A fresh public shift suffices for all coefficients.
We give the exact number of shifts that cause a rounding error.

For the outer product we place the second vector in the last table.
Each pair of input positions in two small blocks gets a distinct
coefficient of their polynomial product. This trades the number
of first-input coordinates per leaf for the number of products
obtained per leaf. The trade keeps the work nearly linear in the
output size plus setup.

\para{Relation to earlier constructions}
Recursive compression is due to earlier work on oblivious tensor
evaluation~\cite{AMR,COP}. LogVOLE~\cite{LogVOLE} already has
efficient ring operations, a randomized root and a public-key mode
for a fixed scalar. We use the coordinate reader of Lu, Cao, Wang
and Ren~\cite{LCWR}, originally developed for garbling, to implement
the recursive step directly over a power-of-two cyclotomic ring.
The resulting analysis charges fresh scalar material on every use
and proves privacy with a uniform reusable string in the standard
model. Section~\ref{sec:ring-costs} compares both directions of
communication, setup and work. The tables have high polylogarithmic
costs. Our bounds do not establish a concrete performance advantage.
\section{The model and the ring}\label{sec:ring-model}

\paragraph{Simultaneous messages.}
We use the message privacy definitions of Liu and Liu~\cite[Definitions~1--4]{LL}.
A public setup produces a common reference string (CRS).
Given this string, the vector holder chooses $x\in\mathbb Z_M^n$ and the
scalar holder chooses $y\in\mathbb Z_M$. Each sends one message before
seeing the other message. Each then computes a local output using the
received message and its own state. Correctness with error $\delta$
means that the outputs satisfy $S-R=xy$ in $\mathbb Z_M^n$ with
probability at least $1-\delta$ for every fixed pair of inputs, over
setup and both parties' coins.

There are two privacy experiments. In each experiment an adversary
sees the CRS, chooses two inputs for one party and receives that
party's message on one of them. Privacy bounds the difference between
the probabilities that the adversary outputs one in the two cases.
In the vector experiment the adversary also sees all setup coins
before choosing the inputs. This is called transparent sender privacy.
In the scalar experiment the adversary receives only the public string
at setup. In the repeated experiments one bit selects the same side
of every adaptively chosen input pair. We require a negligible
advantage for polynomially many queries, with independent invocation
coins and no retained private state. The experiments concern message
privacy. They impose no uniformity requirement on the output shares
and give no guarantee against deviations during evaluation.

\paragraph{Parameters.}
All logarithms are binary. Let $\lambda\ge 2$ be the security parameter,
and let $n\ge 1$ and $M\ge 2$ be polynomially bounded in $\lambda$.
The dimensions and modulus are public integers given in binary.
Set
\[
\begin{aligned}
  u&=\ceil{\log(\lambda+2)}, & N&=2^{\ceil{\log\lambda}},
        & B&=2^u, & Q&=u^3,\\
  q&=2^Q, & L&=Q/u=u^2,
        & m&=2L, & P&=Q+2u^2 .
\end{aligned}
\]
Write $\mathcal R=\mathbb Z[X]/(X^N+1)$ and
$\mathcal R_q=\mathcal R/q\mathcal R$.
Use $[a]_k$ for reduction to $\{0,\ldots,k-1\}$,
coefficientwise for a polynomial. For $j\ge 1$ put $[j]=\{1,\ldots,j\}$.
Decompose each coefficient of $[a]_q$ in radix $B$ and collect
the digits at each position into a polynomial. The resulting column
$d(a)$ of $L$ polynomials and $g=(1,B,\ldots,B^{L-1})^{\mathsf T}$
satisfy
\[
 g^{\mathsf T}d(a)=a \quad\text{in }\mathcal R_q.
\]
Every coefficient of each digit polynomial belongs to $[0,B-1]$.
For $a\in\mathcal R$, let $\|a\|_\infty$ be the largest absolute
coefficient of its representative of degree less than $N$. Then
$\|ab\|_\infty\le N\|a\|_\infty\|b\|_\infty$.

\paragraph{Assumption.}
Fix secret and error distributions on $\mathcal R$ with polynomially
bounded coefficients. Write $E\ge 1$ for the error coefficient bound.
We assume decisional Ring-LWE for these distributions at the displayed
$N,q$. For polynomially many samples, the pairs
\[
 (a_i,s a_i+e_i)\in\mathcal R_q^2
\]
are computationally indistinguishable from independent uniform pairs.
Here all $a_i$ are independent uniform bases, $s$ is one independent
secret, and the $e_i$ are independent errors. This is a direct
assumption at the growing modulus $2^{u^3}$. For the work estimates
we assume samplers using $\widetilde O(NQ)$ bit operations per ring
element. One can use bounded samplers obtained by truncation, adding
the total statistical change to the privacy bounds. The
$\widetilde O$ notation suppresses factors polynomial in $\log\lambda$.

\section{A single randomized digest}\label{sec:ring-protocol}

The vector holder hashes its input up a binary tree. At the root,
it sends a randomized linear projection. The scalar holder sends
one table to initialize shares of the root and one table for each
depth to recover shares of the children. A table depends on the
depth and can be used at every node at that depth. The last table
multiplies each packed block by a constant polynomial, so its
coefficients give the desired scalar products.

The recursion follows Abram, Malavolta and Roy~\cite[Construction~3.6]{AMR}.
We use the unary coordinate reader and its tree traversal from
Lu, Cao, Wang and Ren~\cite[Section~3.1]{LCWR}. We give the formulas
because the first and last steps have different dimensions, and
the choice of the last target determines which products survive
coefficient packing.

\begin{theorem}\label{thm:ring-vole}
Let $r\ge 1$ be the least positive integer with $NL2^r\ge n$.
Under the assumption of Section~\ref{sec:ring-model}, the protocol below
has statistical transparent sender privacy, computational scalar
privacy and negligible probability of any incorrect coordinate.
Both privacy guarantees hold for polynomially many adaptive uses of
one CRS. The CRS contains $m+L+P$ ring elements. The vector holder
sends one ring element. The scalar holder sends
\begin{equation}\label{eq:ring-count}
 C_r=L^2(L+P)+m\bigl((r-1)L+1\bigr)(L+m)
\end{equation}
ring elements and $Q$ bits. A ring element takes $NQ$ bits.
Setup costs $\widetilde O(\lambda)$ bit operations. Each party uses
$\widetilde O(n+\lambda)$ bit operations per invocation.
\end{theorem}

\subsection{Setup and messages}

\paragraph{Setup.}
Publish independent uniform elements
$a_1,\ldots,a_m,A_1,\ldots,A_{L+P}$ of $\mathcal R_q$.
Write $b_i=d(a_i)$. The map
\[
 H(z)=\sum_{i=1}^m b_i z_i\in\mathcal R_q^L
\]
takes the concatenation $z$ of two blocks of $L$ polynomials to
one block. All internal nodes use this same map.

\paragraph{Vector message.}
Pack the canonical representatives of $x$ in consecutive coefficients,
$N$ per polynomial. Pad with zeros to $L2^r$ polynomials and group
every $L$ of them into one leaf. Apply $H$ to each sibling pair,
in left-to-right order, until a single block $w$ remains. Draw $P$
polynomials $\rho_i$ with mutually independent uniform binary
coefficients. Put $v=(w,\rho)$ and send
\begin{equation}\label{eq:ring-h}
 h=\sum_{i=1}^{L+P} A_i v_i.
\end{equation}
Keep $v$ and the tree for local evaluation.

\paragraph{Scalar message.}
Draw independent secrets $s_0,\ldots,s_{r-1}$. Define the columns
\[
 \theta_\ell=g s_\ell\quad(0\le\ell<r),\qquad
 \theta_r=(\tau_y),\qquad
 \tau_y=\floor{q[y]_M/M+1/2}.
\]
In the last target we use the image of the integer $\tau_y$ as
a constant polynomial in $\mathcal R_q$. Write $p_\ell$ for
the number of entries of $\theta_\ell$, so $p_r=1$.
All new secrets, errors and uniform elements in the following
steps are independent, subject to the indicated reuse.

For each $j,c\in[L]$, draw a secret $T_{jc}$ and form the root row
\begin{equation}\label{eq:ring-root}
 V_{jc,i}=T_{jc} A_i + e^{(0)}_{jc,i}
                  +\mathbf 1_{i=j}\theta_{0,c}
       \qquad (i\in[L+P]).
\end{equation}
Here each $e^{(0)}_{jc,i}$ is a fresh error.

At each depth $0\le\ell<r$ form one table as follows. Suppress $\ell$
on the entries within that table. For every $j\in[m]$ and
$c\in[p_{\ell+1}]$, draw a uniform column $U_{jc}\in\mathcal R_q^L$,
a column $F_{jc}$ of $L$ errors and $m$ errors $e_{jc,i}$. Form
\begin{equation}\label{eq:ring-row}
 C_{jc,i}=(s_\ell U_{jc}+F_{jc})^{\mathsf T} b_i
             +e_{jc,i}-\mathbf 1_{i=j}\theta_{\ell+1,c}
       \qquad (i\in[m]).
\end{equation}
The column $F_{jc}$ is shared across the $m$ entries of this row.
Send the root rows, all $(U_{jc},C_{jc})$ and a fresh independent
uniform $\alpha\in\mathbb Z_q$ in one message. Keep the $T_{jc}$,
the columns $U_{jc}$ and $\alpha$.

\subsection{Local evaluation}

At the root the vector and scalar holders respectively compute
\[
 S_{jc}=\sum_i V_{jc,i} v_i,\qquad R_{jc}=T_{jc} h .
\]
At a node of depth $\ell<r$, let $z$ concatenate its two children.
Only the vector holder needs $z$. With the table for depth $\ell$,
the two parties compute
\begin{equation}\label{eq:ring-read}
\begin{aligned}
 S'_{jc}
   &=\sum_{a,k\in[L]} d(U_{jc,a})_k S_{ak}
                          -\sum_{i=1}^m C_{jc,i} z_i,\\
 R'_{jc}
   &=\sum_{a,k\in[L]} d(U_{jc,a})_k R_{ak}.
\end{aligned}
\end{equation}
The first $L$ rows go to the left child and the last $L$ rows
to the right child, renumbered from one. Thus every internal node has
an $L$-by-$L$ array at each party, and each leaf has an $L$-by-one
array. All computations so far take place in $\mathcal R_q$.

Read the coefficients of the leaf arrays in input order, omitting
padding. For each retained coefficient $a$ each party outputs
\begin{equation}\label{eq:ring-round}
 f_\alpha(a)=\floor{\frac{M[a+\alpha]_q}{q}}\pmod M .
\end{equation}
The same $\alpha$ serves all coordinates. We call the quantities
before this conversion the raw shares.

\section{Correctness with a single conversion}\label{sec:ring-correctness}

We first track the error over the integers. The two terms involving
the source secret cancel at each step. The only multipliers of the
inherited error are digit polynomials. This lets us carry the error
through the whole computation before rounding.

\begin{lemma}\label{lem:ring-error}
Put
\[
 H_* = M\bigl(mN(B-1)\bigr)^r,\qquad
 E_0=NE(LH_*+P),\qquad
 E_{\ell+1}=NL^2(B-1)E_\ell+N(L+m)EH_* .
\]
For a block $w'$ at depth $\ell$, its raw arrays satisfy
\begin{equation}\label{eq:ring-invariant}
 S_{jc}-R_{jc}=w'_j\theta_{\ell,c}+\eta_{jc}
    \quad\text{in }\mathcal R_q,\qquad
 \|\eta_{jc}\|_\infty\le E_\ell
\end{equation}
for errors $\eta_{jc}$ lifted to $\mathcal R$.
\end{lemma}

\begin{proof}
Lift the input coefficients and the digits to their canonical
representatives and compute the tree over $\mathcal R$. Each
application of $H$ increases the coefficient bound by a factor
at most $mN(B-1)$, so every block has a lift bounded by $H_*$.
These lifts reduce to the actual blocks modulo $q$.

At the root, substituting~\eqref{eq:ring-h} and~\eqref{eq:ring-root}
gives error $\sum_i e^{(0)}_{jc,i}v_i$, bounded by $E_0$. At depth
$\ell$ the parent is $H(z)$ and $\theta_{\ell,k}=g_k s_\ell$.
The contribution of the main terms in the first sum of
$S'_{jc}-R'_{jc}$ is
\[
 \sum_{a,k\in[L]} d(U_{jc,a})_k H(z)_a g_k s_\ell
    = s_\ell U_{jc}^{\mathsf T} H(z).
\]
This cancels the source term from~\eqref{eq:ring-row}, leaving
$z_j\theta_{\ell+1,c}$ and error
\begin{equation}\label{eq:ring-error}
 \eta'_{jc}=\sum_{a,k\in[L]} d(U_{jc,a})_k\eta_{ak}
                -F_{jc}^{\mathsf T} H(z)-\sum_{i=1}^m e_{jc,i}z_i .
\end{equation}
The first sum has $L^2$ products with digit coefficients bounded by
$B-1$. The other two sums have $L+m$ products of an error with
a block entry. The ring product bound gives $E_{\ell+1}$.
\end{proof}

\begin{lemma}\label{lem:ring-round}
Fix integer representatives $S_*,R_*$ of two raw coefficients.
Choose an integer $D$ congruent to $S_*-R_*$ modulo $q$ and let
$k\in\mathbb Z$. Put $h_0=MD-qk$. If $|h_0|<q$, then
\[
 \Pr_\alpha\bigl[f_\alpha(S_*)-f_\alpha(R_*)\ne k
                      \pmod M\bigr]=|h_0|/q.
\]
For arbitrary $h_0$ the probability is at most $\min\{1,|h_0|/q\}$.
\end{lemma}

\begin{proof}
Removing the reduction inside the floor in~\eqref{eq:ring-round}
changes the result by a multiple of $M$. With
$a=[M(R_*+\alpha)]_q$, the difference of the converted shares minus
$k$ is therefore congruent to
\[
 \floor{\frac{a+h_0}{q}} \pmod M .
\]
Write $c=\gcd(M,q)$. The residue $a$ is uniform on
$0,c,\ldots,q-c$, and $c$ divides $h_0$. If $0\le h_0<q$,
the floor is one on the $h_0/c$ residues with $a\ge q-h_0$
and zero elsewhere. If $-q<h_0<0$, it is $-1$ on the
$|h_0|/c$ residues with $a<-h_0$ and zero elsewhere.
Since $M\ge2$, both nonzero values give errors. For $|h_0|\ge q$
the claimed upper bound is immediate.
\end{proof}

\paragraph{Total error.}
Condition on all choices except the fresh shift $\alpha$.
For an input coordinate $i$, take
$D=[x_i]_M\tau_y+\eta_i$ from Lemma~\ref{lem:ring-error} and
$k=[x_i]_M[y]_M$. We have $|MD-qk|\le M(E_r+M/2)$.
Lemma~\ref{lem:ring-round} and a union bound give total failure probability
at most
\begin{equation}\label{eq:ring-total}
 \delta=\min\{1,nM(E_r+M/2)/q\}.
\end{equation}
Here $r=O(u)$ and the logarithms of $m,N,B,M,E$ are $O(u)$.
Consequently $\log H_*=O(u^2)$. The recursion for $E_\ell$
multiplies the inherited error by $2^{O(u)}$ per level and adds
at most $2^{O(u^2)}$ per level. Hence $\log E_r=O(u^2)$ and
$\delta\le 2^{-u^3+O(u^2)}$ is negligible. The bound holds for
every CRS and all input choices made before the fresh shift,
including choices based on earlier invocations. A union bound over
$t$ adaptive invocations gives total failure probability at most
$t\delta$.

\section{Privacy}\label{sec:ring-privacy}

\subsection{Hiding the vector with public setup coins}

Only the last projection leaves the vector holder. A randomized
root also appears in LogVOLE~\cite[Section~6.4 and Appendix~A.2]{LogVOLE}.
For our binary randomizer we compute the collision probability
directly by the ideal method of Boudgoust and Lapiha~\cite[Theorem~4]{BL}.
This treats nonzero differences that are zero divisors in $\mathcal R_q$.

\begin{lemma}\label{lem:ring-pad}
Let $A'=(A_{L+1},\ldots,A_{L+P})$ and $Z=\sum_i A'_i\rho_i$.
For fixed $A'$ let $\Delta(A')$ denote the statistical distance
between $Z$ and a uniform element of $\mathcal R_q$. Then
\[
 \mathbb E_{A'}\Delta(A')
 \le \frac12\left(
      \sum_{j=1}^{N}2^{j-1-Pj}
       +(2^{NQ}-2^N)2^{-PN}
      \right)^{1/2}.
\]
\end{lemma}

\begin{proof}
Put $\pi=1+X$. The quotient $\mathcal R_q/(\pi)$ has order two,
by substituting $X=-1$. Since $N$ is a power of two,
$\pi^N=1+X^N=0$ modulo two. Thus $(\pi^N)\subseteq(2)$ and
$\pi^{NQ}=0$ in $\mathcal R_q$. Each quotient
$(\pi^j)/(\pi^{j+1})$ for $0\le j<NQ$ has order at most two,
being a homomorphic image of $\mathcal R_q/(\pi)$.
Their orders multiply to $|\mathcal R_q|=2^{NQ}$, so every one
has order two. In particular,
\[
 |(\pi^j)|=2^{NQ-j}\quad(0\le j\le NQ),
 \qquad (\pi^N)=(2),
\]
where the last equality follows by comparing orders.
An element outside $(\pi)$ equals one plus a nilpotent and is a unit.
Consequently an element of $(\pi^j)\setminus(\pi^{j+1})$ generates
$(\pi^j)$.

Take independent binary vectors $\rho,\rho'$ as in the protocol.
Let $J$ be the largest $j\le NQ$ with every $\rho_i-\rho'_i$
in $(\pi^j)$. For these fixed differences the image of
$A'\mapsto\sum_i A'_i(\rho_i-\rho'_i)$ is exactly $(\pi^J)$,
also when $J=NQ$. Uniform $A'$ gives a uniform image, hence
a collision with probability $2^{J-NQ}$.

Modulo two each difference is uniform in
$\mathcal R_q/(2)=\mathbb F_2[\pi]/(\pi^N)$.
For $1\le j\le N$, membership in $(\pi^j)$ can be tested
modulo two, and $\Pr[J\ge j]=2^{-Pj}$. At $j=N$ this event
already forces equality of the original binary vectors. Thus
$\Pr[J\ge j]=2^{-PN}$ for $N<j\le NQ$.

Write $\mathrm{cp}(A')$ for the collision probability over
$\rho,\rho'$ at fixed $A'$. We obtain
\begin{align*}
 2^{NQ}\mathbb E_{A'}\mathrm{cp}(A')-1
 &=\mathbb E\,2^J-1
   =\sum_{j=1}^{NQ}2^{j-1}\Pr[J\ge j]\\
 &=\sum_{j=1}^N2^{j-1-Pj}+(2^{NQ}-2^N)2^{-PN}.
\end{align*}
Cauchy--Schwarz first over the elements and then over $A'$ gives
the desired bound.
\end{proof}

For any fixed setup and input, the distribution of $h$ is a
translation of the conditional distribution of $Z$. Translation
preserves distance to uniform. This holds for each input chosen
after seeing all setup coins. Thus the single-query vector
advantage is at most $2\mathbb E_{A'}\Delta(A')$, which is
negligible since the sum in Lemma~\ref{lem:ring-pad} is
$O(2^{-P})+O(2^{-N(P-Q)})$.
The distance bound averages over honest setup. For example, if
all the tail bases were zero, they would provide no masking.

\subsection{Hiding the scalar}

\begin{lemma}\label{lem:ring-target}
The scalar tables, without the independent shift, are
computationally indistinguishable from independent uniform ring
elements given the CRS. This holds when the last target is any
efficiently chosen element of $\mathcal R_q$ selected after setup.
\end{lemma}

\begin{proof}
First replace the $L^2$ rows in~\eqref{eq:ring-root} one by one.
For a single row use the $L+P$ bases of a Ring-LWE challenge as
the public $A_i$. Draw all other secrets locally, including $s_0$,
and add the known target to the challenge responses in the
indicated position. The real case has exactly the required common
secret $T_{jc}$ for that row. The random case gives a uniform row.
All other rows can be sampled in their current distributions using
the same public bases.

Next proceed through the tables from depth zero to $r-1$.
When we reach depth $\ell$, all earlier occurrences of $s_\ell$
have disappeared. Use a single Ring-LWE challenge with
$Lm p_{\ell+1}$ samples to replace the hidden columns
$s_\ell U_{jc}+F_{jc}$ jointly by independent uniform columns.
The challenge bases are exactly the entries of the visible
$U_{jc}$. The target is known to the reduction because it
samples $s_{\ell+1}$ when $\ell+1<r$, and at the last depth
the target has already been chosen.

A remaining row has the form
\[
 W^{\mathsf T}b_i+e_i-\mathbf 1_{i=j}\theta_{\ell+1,c}
       \qquad(i\in[m])
\]
for one hidden uniform column $W$, independent of the visible
$U_{jc}$. We use the row argument of Li, Lin and Lu
\cite[Lemma~4.14]{LLL} as in~\cite[Lemma~2]{LCWR}.
For a challenge $(a_i,w_i)_{i\in[m]}$ publish its bases in the CRS.
Draw an independent uniform $W'\in\mathcal R_q^L$ and use
\[
 w_i+(W')^{\mathsf T}b_i-\mathbf 1_{i=j}\theta_{\ell+1,c}.
\]
For real samples $w_i=\xi a_i+e_i$, the effective column is
$W'+\xi g$ because $g^{\mathsf T}b_i=a_i$. It is uniform and
independent of the other rows. For uniform responses the entire
row is uniform. Neither hidden column is published. Other rows
and later tables use locally chosen coins and the same public
$a_i$, so the reduction can generate them exactly. Repeat for
each row before moving to the next depth.

Whenever a reduction embeds challenge bases in the CRS, it does so
before the target is chosen. For a fixed choice of challenge branch
there are
\[
 L^2+r+m\bigl((r-1)L+1\bigr)
\]
transitions. In the last experiment all public table entries
are independent uniform elements, regardless of the target.
\end{proof}

Apply Lemma~\ref{lem:ring-target} to the two possible targets and
include the independent shift in both experiments. This proves
single-query scalar privacy. In either privacy experiment with $t$
queries, switch replies from the first to the second input in query
order. A reduction embeds one challenge and generates every other
reply publicly with fresh coins. Choosing the switched index uniformly
loses a factor at most $t$, including for adaptive queries padded to
length $t$~\cite[Lemma~2]{LL}.

\section{Costs and comparisons}\label{sec:ring-costs}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:ring-vole}]
The preceding sections establish correctness and privacy. The CRS
and vector message lengths follow from setup and~\eqref{eq:ring-h}.
There are $L^2$ root rows of $L+P$ elements. A depth-$\ell$ table
has $m p_{\ell+1}$ rows of $L+m$ elements. Adding them gives
\eqref{eq:ring-count}. Since $r=O(u)$, we have $C_r=O(u^7)$.
Thus the CRS takes $O(Nu^6)$ bits and the two messages take $Nu^3$
and $O(Nu^{10})$ bits, respectively.

For two polynomials of degree less than $N$ with $Q$-bit
coefficients, integer convolution can be computed in
$\widetilde O(NQ)$ bit operations. For example, space the input
coefficients by $2Q+\ceil{\log N}+1$ bits, multiply the resulting
integers by fast integer multiplication, unpack the convolution
and fold the high terms with a minus sign. Reducing modulo $q$
then gives multiplication in $\mathcal R_q$. Sampling the CRS and
computing all digit columns take $\widetilde O(N)$ bit operations.

On the scalar side each root row uses $L+P$ products. A row
of~\eqref{eq:ring-row} uses at most $L+mL$ products. On the vector
side each internal node takes $mL$ products to hash, followed by
$L+P$ products at the final projection. Initializing the shares
takes $L^2(L+P)$ products on the vector side and $L^2$ on the scalar
side. At each internal node the vector holder uses at most
$m p_{\ell+1}(L^2+m)$ products and the scalar holder at most
$m p_{\ell+1}L^2$. Additions and digit decompositions have the same
bit bound up to logarithmic factors. The tree has
$O(1+n/(NL))$ nodes by minimality of $r$. The final conversion
uses $\widetilde O(n)$ bit operations. These costs include generating
fresh tables on every invocation and give the claimed work bounds.
\end{proof}

\paragraph{A direct packed protocol under the same assumption.}
A useful comparison sends one projection for each packed input
polynomial $X_0$, with no tree. Publish $1+P$ uniform bases $A_i$
and use $v=(X_0,\rho)$ with a fresh binary pad for every polynomial.
The scalar holder sends one row
$V_i=T A_i+e_i+\mathbf 1_{i=1}\tau_y$ and one shift for the
whole vector. For each $h=\sum_i A_i v_i$ the raw difference is
$\sum_i V_i v_i-Th=\tau_y X_0+\sum_i e_i v_i$.
Lemma~\ref{lem:ring-pad} applies separately to the independent pads,
the root-row reduction gives scalar privacy, and the error bound
in~\eqref{eq:ring-total} holds with $NE(M+P)$ in place of $E_r$.

The direct protocol uses $\ceil{n/N}$ ring elements in the vector
direction and $1+P$ elements plus $Q$ bits in the other direction.
Setup and scalar message generation each use $O(1+P)$ ring samples
or products. Evaluation uses $O((1+P)\ceil{n/N})$ products on the
vector side and $\ceil{n/N}$ on the scalar side. The tree reduces
total online communication exactly when $\ceil{n/N}>C_r-P$ in
these units. Charging one copy of the CRS over $t$ invocations
raises this threshold by $(m+L-1)/t$. In particular, for
$n=\omega(\lambda u^7)$ the tree uses asymptotically less
communication even with setup included. The direct protocol has
a smaller CRS and much smaller tables.

\paragraph{Related protocols.}
Abram, Roy and Scholl~\cite[Theorem~7 and Corollary~1]{ARS}
reuse an encoding across blocks to achieve $O(n^{2/3})$
communication per party up to security and domain factors.
Abram, Malavolta and Roy~\cite[Sections~3.2--3.4]{AMR}
already obtain logarithmic dependence on the long input length
using LWE. At digest dimension $k$, tree arity $t$ and depth $a$,
their Construction~3.6 sends a $k$-entry digest and $a$ matrices
of size $(tk)\times(tk^2)$ for a right block of length $k$.
Cong, Orsini and Pohle~\cite[Section~3.1 and Appendix~A]{COP}
describe a private root, intermediate rounding and lifting,
and discuss ring packing. Here the digit reader implements the
recursive step under the stated Ring-LWE assumption. In particular,
it avoids the need for a ring analogue of the binary matrix
argument discussed in~\cite[Appendix~G.2]{LogVOLE}.

LogVOLE~\cite[Sections~4.4, 9 and 12.1]{LogVOLE} gives an efficient
Ring-LWE protocol with a public-key mode. The scalar holder publishes
material for a fixed scalar and the vector holder sends a randomized
root digest per query. With the fixed widths in their cost analysis,
the setup and query each cost a constant number of their ring
elements and the query uses a linear number of ring operations
in the packed input length. Changing the scalar would require
charging the scalar-dependent material again. Their semi-honest
theorem uses a programmable random oracle and an ideal functionality
that specifies the output masks. Here the reusable string consists
only of uniform bases and the scalar-dependent material is charged
on every invocation. Our comparison concerns the simultaneous
message games of Section~\ref{sec:ring-model}.

In those games Liu and Liu~\cite[Theorems~5 and~6]{LL} send one
group element in the vector direction and three under SXDH or
two under $n$-DBDHE in the scalar direction. Their CRSs have
$2n^2+2n+3$ and $3n+1$ group elements, respectively.
Their distributed discrete logarithm conversion gives inverse
polynomial error at polynomial cost. Our modulus and table count
give an asymptotic tradeoff with negligible error. A constant
number of ordinary group elements under SXDH with a linear CRS
remains a separate question.

\section{Packing both inputs of an outer product}\label{sec:ring-outer}

The output of oblivious tensor evaluation on two vectors is an
additive sharing of every pairwise product~\cite{AMR,COP}.
By Kronecker substitution we can put a short second vector into
one terminal target. Each leaf polynomial then holds fewer values
of the first input, with extra work proportional to the number
of output coordinates up to logarithmic factors.

\begin{theorem}\label{thm:ring-outer}
Let $d\ge1$ be polynomially bounded in $\lambda$.
Under the assumption of Section~\ref{sec:ring-model}, the holders
of $x\in\mathbb Z_M^n$ and $y\in\mathbb Z_M^d$ can obtain
subtractive shares of $xy^{\mathsf T}$ with negligible total error.
The message privacy guarantees of Theorem~\ref{thm:ring-vole}
hold for the respective vectors. The CRS is unchanged. The first
message has $NQ$ bits and the second has
$\widetilde O(\lambda+d)$ bits. Each party uses
$\widetilde O(nd+\lambda)$ bit operations.
\end{theorem}

\begin{proof}
Put
\[
 w_y=\min\{N,2^{\ceil{\log d}}\},\qquad
 w_x=N/w_y,\qquad D_y=\ceil{d/w_y}.
\]
Take $r$ minimal subject to $r\ge 1$ and $w_x L2^r\ge n$.
Pad both inputs by zeros as necessary. In the leaf polynomials
place $w_x$ consecutive input values in the lowest coefficients.
The last target has $D_y$ entries, one per output column of the
reader. With block indices $i,j$ starting at zero, define
\[
 X_i=\sum_{a=0}^{w_x-1}[x_{iw_x+a+1}]_M X^a,\qquad
 Y_j=\sum_{b=0}^{w_y-1}\tau_{y_{jw_y+b+1}} X^{w_x b}.
\]
Here $X_i$ is a leaf entry and $Y_j$ is entry $j+1$ of
$\theta_r$. In particular $p_r=D_y$. Use independent final
rows as in~\eqref{eq:ring-row} for all these columns.

The exponents $a+w_xb$ are distinct and range from zero to $N-1$.
Thus no term of $X_iY_j$ is folded by $X^N=-1$, and its coefficient
at $a+w_x b$ is
$[x_{iw_x+a+1}]_M\tau_{y_{jw_y+b+1}}$.
The error in~\eqref{eq:ring-error} is independent of the size of
the terminal target. The same $E_r$ therefore applies to each
product. Using one shift and omitting padding gives total error
at most $\min\{1,ndM(E_r+M/2)/q\}$. This remains negligible
because $r=O(u)$. The first message uses the same randomizer,
and the last table uses the same common-secret replacement and
one row replacement per address and column. All targets are known
to the reduction and all sample counts remain polynomial.

The second message has $Q$ bits in addition to
\[
 L^2(L+P)+m\bigl((r-1)L+D_y\bigr)(L+m)
\]
ring elements. We have $D_y=\ceil{d/N}$ since $w_y\ge d$
when $d\le N$. This gives the stated communication.
There are $O(1+n/(Lw_x))$ nodes and each costs at most
$\widetilde O(ND_y)$ bit operations, which also covers the
generation of the tables. Now $ND_y<N+d$ and $w_yD_y\le 2d$,
so
\[
 ND_y\left(1+\frac{n}{Lw_x}\right)
     =ND_y+\frac{n w_yD_y}{L}
     =O(\lambda+nd).
\]
Reading out the $nd$ coordinates has cost $\widetilde O(nd)$.
\end{proof}

For comparison, the first holder could reuse a single digest
while the second sends $d$ independent scalar encodings. The
packing above reduces the number of final targets from $d$ to
$\ceil{d/N}$ and uses a common set of internal tables. With public
dimensions one can transpose the output to put the shorter input
in the second position. In that case transparent privacy applies
to the longer input.

\section{Shortening the scalar message with obfuscation}\label{sec:ring-short}

We now consider a different tradeoff for the original scalar
problem. Public setup can include an obfuscated program that
reconstructs the tables from a short message. The method uses
the pseudorandom tags of Sahai and Waters~\cite[Section~5.1]{SW}.
The additional requirement here is that anyone can recover a full
table at \emph{any} tag and for any supplied shift. An affine
identity lets one table answer all those requests at a selected tag.

\paragraph{The affine identity.}
Write $\mathcal E(v;\omega)$ for the public tables of
Section~\ref{sec:ring-protocol} with terminal constant $v\in\mathbb Z_q$
and random tape $\omega$, excluding $\alpha$. Let $T(\omega)$
be the array of root secrets. The other data needed by the scalar
holder are available in the public tables and the separate shift.
Define $\mathcal L(z)$ to be zero except for the constant term
$-z$ at $i=j$ in each last-depth row of~\eqref{eq:ring-row}.
For every tape,
\begin{equation}\label{eq:ring-affine}
 \mathcal E(v+z;\omega)=\mathcal E(v;\omega)+\mathcal L(z).
\end{equation}
The private array $T(\omega)$ is independent of $v$.
Lemma~\ref{lem:ring-target} applies to all constants in $\mathbb Z_q$,
including values outside the image of $y\mapsto\tau_y$.

\begin{theorem}\label{thm:ring-short}
In addition to the Ring-LWE assumption, assume indistinguishability
obfuscation for polynomial-size circuits, a selectively puncturable
pseudorandom function and a pseudorandom generator stretching
$\lambda$ bits to $2\lambda$ bits. Use polynomial security against
nonuniform adversaries, exact circuit functionality and exact
punctured evaluation away from the puncture. Use a fixed-length
tape with bounded sampling on all tapes. Then the security and
correctness conclusions of Theorem~\ref{thm:ring-vole} hold with
messages of lengths
\[
 NQ \quad\text{and}\quad \lambda+u^2+2Q
\]
bits for all sufficiently large $\lambda$. Setup size and time
are $\poly(\lambda,\log n)$. Each party uses
$\widetilde O(n+\lambda)+\poly(\lambda,\log n)$ bit operations.
\end{theorem}

\begin{proof}
Let $G$ be the first $\lambda+u^2$ output bits of the generator.
This length is at most $2\lambda$ eventually, and truncation
preserves pseudorandomness. On tags of this length let
$F_K(t)=(\gamma_t,\omega_t)$, parsed as a $Q$-bit element of
$\mathbb Z_q$ and a complete table tape. Selective puncturing
means that for a tag fixed before key generation, the value at
that tag remains pseudorandom given a key that evaluates the
function everywhere else.

Independently of the ring CRS, draw $K$. Include in the CRS one
obfuscation of a circuit with the ring CRS and $K$ fixed internally.
The two public operations of this circuit are
\[
\begin{aligned}
 \mathsf{State}(s)&=(\gamma_{G(s)},T(\omega_{G(s)})),\\
 \mathsf{Table}(t,z)&=\mathcal E(-\gamma_t;\omega_t)+\mathcal L(z).
\end{aligned}
\]
The first operation takes a $\lambda$-bit seed, the second a tag
and an element of $\mathbb Z_q$. Use fixed input formats, identical
rejection of malformed inputs and a common padded circuit size
allowing a punctured key, an exceptional tag and a full table.

The scalar holder samples a fresh seed $s$, obtains its state,
draws an independent uniform $\alpha\in\mathbb Z_q$ and sends
\[
 (t,z,\alpha)=\bigl(G(s),\tau_y+\gamma_{G(s)},\alpha\bigr).
\]
Both holders evaluate $\mathsf{Table}(t,z)$ and use the original
local algorithms. The vector holder independently sends the
unchanged $h$. By~\eqref{eq:ring-affine}, the recovered table is
exactly $\mathcal E(\tau_y;\omega_t)$, with the matching private
array. Conditional on setup, both inputs and every other coin,
the fresh $\alpha$ still gives~\eqref{eq:ring-total}. Transparent
sender privacy continues to follow from Lemma~\ref{lem:ring-pad}
even given the program's setup coins.

For scalar privacy, fix one challenge branch. The adversary sees
the program before choosing the two scalars. We make the following
changes to the experiment.
\begin{enumerate}
\item Replace the transmitted tag by an independent uniform $t_*$
and answer with $z=\tau_y+\gamma_{t_*}$. A generator reduction
knows $K$ and can do this after the adversary chooses its inputs.
The challenge sends neither the seed nor the array of root secrets.
Knowing $y$ lets one recover $\gamma_{t_*}$ from $z$. The reduction
knows $K$ and computes that mask directly from the given tag.

\item Puncture $F_K$ at $t_*$ and store the true value there
explicitly for both operations. This is an everywhere equivalent
circuit, so obfuscation security applies. Now replace the stored
value by independent uniform $(\gamma,\omega)$, using the same
$\gamma$ in the challenge. The tag is independent of $K$ and
can be chosen before key generation. A puncturing reduction can
construct this circuit, obfuscate it and answer the challenge given
only the punctured key and the supplied value.

\item At $t_*$ store only
$D_*=\mathcal E(-\gamma;\omega)$ and return
$D_*+\mathcal L(z')$ on every $\mathsf{Table}(t_*,z')$ query.
Let the state operation return a fixed default if it reaches
$t_*$. Keep $\gamma$ outside the program for the challenge.
The two versions compute identical functions whenever
$t_*\notin\operatorname{im}G$, since the state operation then
cannot reach this tag. The probability of the exceptional event is
at most $2^{-u^2}$. For the good tags the obfuscation guarantee
holds uniformly by nonuniform security. Indeed, a nonnegligible
gap for the average over good tags would allow one such tag per
parameter to be fixed as advice, with the remaining coins sampled
by the reduction. No test for image membership is needed.

\item Replace $D_*$ by $\mathcal E(0;\omega')$ for an independent
uniform tape $\omega'$. Given the ring CRS, a reduction samples
$\gamma$ and requests the two targets $-\gamma,0$ before it
constructs the public program. It can insert the returned table
directly. It retains $\gamma$ and answers the adversary's eventual
input pair on the fixed branch. This change follows from
Lemma~\ref{lem:ring-target}, and works for arbitrary queries to
the public circuit.
\end{enumerate}
The public program and tag are now independent of $\gamma$.
Consequently $z$ is uniform even conditioned on both chosen
inputs and the preceding view. This last experiment is the same
for both branches. The single-query argument extends to repeated
use because any other reply can be generated by running the
public circuit on a fresh seed.

The circuit computes one table, with size polynomial in
$\lambda$ and $\log n$. The same bound applies to obfuscation,
to each of the two table calls and to the one state call.
The original local evaluation costs are unchanged. The message
contains the truncated tag and two $Q$-bit residues.
\end{proof}

The table replacement in the privacy proof uses the affine
action in~\eqref{eq:ring-affine}, target privacy over the full
additive group and the ability to compute the private state from
the tape alone. It therefore applies to other encodings with
these properties under the same obfuscation and pseudorandomness
assumptions.
For correctness under this replacement one also needs a guarantee
for the tapes produced by the program. Here that guarantee follows
from the deterministic error bound for every tape and the
independently transmitted rounding shift.
\appendix
\section{Scope of formal verification}

The \href{https://github.com/guyz/papers/tree/main/2026/mpc/ring-vole/Lean}{accompanying Lean sources}
use Lean 4.36.0 and its standard library. We describe the hypotheses
explicitly because the formal results cover parts of the argument.

\para{Reading a coordinate}
Over an arbitrary commutative ring, \code{Algebra.read} checks
\eqref{eq:ring-error} with finite list sums. Its hypotheses are the
parent share equations, the digit identities, and a selector whose
weighted sum is the requested coordinate. It uses
\code{Algebra.weightedDifference} and finite-sum identities proved in
the file. \code{Algebra.reprogram} checks the equality giving the
hidden row coefficient $W'+\xi g$, one summand at a time.

\para{Conversion}
\code{Conversion.exactCount} proves the exact count in
Lemma~\ref{lem:ring-round}. For natural $q>0$, integer $M\ge2$,
and integers $b,D,k$ with $-q<MD-qk<q$, the sum of the failure
indicators for $b+D,b$ over the $q$ shifts is $|MD-qk|$. It uses
integer division and remainder. The proof telescopes the translated
floor sums via \code{Conversion.sumResidues} and
\code{Conversion.signedCount}, in place of counting a subgroup.
The standard library supplies the division and remainder laws.

\para{Packing and the affine table}
\code{Packing.belowDegree}, \code{Packing.decode} and
\code{Packing.unique} check the range, inverse and injectivity of
$a+w_x b$ under the index bounds. Over a commutative ring,
\code{Packing.productAt} evaluates the explicit folded double sum
at such a position for $a<w_x,b<w_y$. With $w_x>0$ and
$k<w_xw_y$, \code{Packing.allCoefficients} identifies its value
by quotient and remainder. These use a coefficient formula for
negacyclic multiplication. \code{Packing.affine},
\code{Packing.programmed} and \code{Packing.honest} establish the
affine and recovery identities for any table of base values and
any Boolean diagonal mask. The code does not instantiate a polynomial
quotient or implement a cryptographic sampler.

The combined tree invariant and its norm estimates, the collision
analysis over ideals, privacy reductions, obfuscation hybrids and
cost bounds are mathematical arguments in this paper. They are
outside the formalization. The accompanying numerical checks use
small rings and fixed randomness to test identities and layouts.

\end{document}